\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={The Query Cost of Amplifying a Product of Block-Encoded Unitaries}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\title[Amplifying a product of block-encoded unitaries]{The Query Cost of Amplifying a Product of Block-Encoded Unitaries}
\author{Luca Blanchi}
\date{December 22, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Given block encodings of $yU_1,\ldots,yU_k$ with known $0<y\le1$, how many queries are needed to implement $U_k\cdots U_1$? With coherent access to the encodings and their inverses, the worst-case cost at fixed operator norm error $\varepsilon\in(0,1)$ is $(k+O_\varepsilon(1+h))/y$, where $h=(k(1-y^2)/2)^{1/3}$. For $\varepsilon\le 10^{-3}$ and $h\ge20$ the cost exceeds $(k+h/50)/y$. We determine the exponential rate below threshold and give an achievable overlap in the transition window in terms of the Airy function. The algorithm transports a wave packet through the product. The converse uses a zero of high order in the overlap polynomial and applies also to individual sign queries for Clifford sums.
\end{abstract}
\maketitle

\section{Amplifying a product}

Multiplying $k$ block encodings with amplitude $y$ leaves amplitude $y^k$ on the desired output. One remedy is to amplify each block separately. For small $y$, exact oblivious amplitude amplification \cite{GSLW} uses about $\pi/(2y)$ calls per factor. We show that the cost per factor approaches $1/y$ if we amplify a long product as a whole. We also determine how much extra work is needed near this limit.

Let $B_j$ be unitaries with a designated block
\[
 (\langle 0|\otimes I)B_j(|0\rangle\otimes I)=yU_j,\qquad 1\le j\le k,
\]
where the $U_j$ are unitaries acting on the same finite-dimensional space. We allow all unitary completions and arbitrary finite dimensions. One query applies the direct sum of $I$, all $B_j$ and all $B_j^*$. Thus both the index and the direction are under coherent control. Known gates are free. The algorithm may depend on the dimensions and on $y$.

The output of a circuit $C$ is a block $L^*CR$ between fixed isometries. Its error is
$\|L^*CR-U_k\cdots U_1\|$ in operator norm, with the phase fixed and without renormalization. Write $e_{t,k}(y)$ for the optimal worst-case error with at most $t$ queries, taking the supremum of the dimension-specific optima. Let $Q_\varepsilon(k,y)$ be the least $t$ with $e_{t,k}(y)\le\varepsilon$.

The natural scale for the excess in $yQ_\varepsilon$ is
\[
 h=\left(\frac{k(1-y^2)}{2}\right)^{1/3}.
\]
It shrinks as the encoding approaches unit amplitude.

\begin{theorem}\label{th:main}
For every fixed $0<\varepsilon<1$,
\[
 yQ_\varepsilon(k,y)=k+O_\varepsilon(1+h)
 \qquad(0<y\le1).
\]
If $h\ge20$ and $\varepsilon\le10^{-3}$, then $yQ_\varepsilon(k,y)> k+h/50$.
\end{theorem}

Our walk has maximum speed $y$. Near the momentum of maximum speed the phase is linear up to a cubic error, so a packet of width proportional to $k^{1/3}$ suffices. To show that arbitrary circuits face the same obstruction we average over hidden signs. The resulting polynomial has a zero of order at least $k$. A single estimate for such polynomials also controls the regime of exponentially small overlap.

More precisely, $1-e_{t,k}(y)$ is the guaranteed improvement over returning the zero block. Set $A(s)=\operatorname{arsinh}(y\sinh s)$.

\begin{theorem}\label{th:rate}
For fixed $0<y<1$ and $1\le r\le1/y$,
\[
 \lim_{k\to\infty}-\frac1k\log(1-e_{\lfloor rk\rfloor,k}(y))
 =\sup_{s\ge0}\{s-rA(s)\}.
\]
For $t<k$ the error is one.
\end{theorem}

The converse already holds for scalar targets and two-dimensional encodings. Section~\ref{sec:cliff} gives a different example where the algorithm has access to every sign in a linear combination defining each target. There the same theorems hold although the algorithm need never call the block encoding used in our upper bound.

\subsection*{Related work}
Product constructions such as \cite{DLX} address the cost of encoding matrix products. Here the output must have amplitude close to one. In the reflection model the purifier of Belovs and Jeffery \cite[Theorem 3.7]{BJ} has query weight $1/y$ at gap $y=2\delta$ in their notation. Low \cite[Sections 5.2--5.3.1]{Low} studies compositions of matrix transformations via transfer functions. We ask for a bound on the number of calls in every run and determine the order of its correction at small error.

Our construction uses a circuit clock \cite{CGD} and qubitization \cite{LC}. Osborne and Linden \cite{OL} used packets of cube-root width in a spin chain. The dispersion relation below also occurs in the discrete walk of Bisio, D'Ariano and Tosini \cite{BDT}. Sunada and Tate \cite[Theorems 1.3 and 1.4]{ST} describe the transition and large deviations of walks on the line. To prove optimality among arbitrary query algorithms we derive a bound for incomplete polynomials, whose restricted range was studied by Saff and Varga \cite{SV}.

\section{A walk carrying the product}\label{sec:walk}

\subsection{Removing the unitaries from the walk}
On a line every backtrack cancels a unitary against its inverse. Thus propagation from one end of the line to the other applies the ordered product independently of the path.

Put $U_j$ on the edge from $j-1$ to $j$ of the integer line. Outside $1\le j\le k$ use known encodings of $yI$. At each vertex the isometry $V$ prepares the equal superposition of the two incident half-edges and initializes the encoding ancilla to zero. The involution $O$ interchanges the ends of each edge, applying $B_j$ to the right and $B_j^*$ to the left. This uses one query. A circuit on a finite interval suffices throughout, since endpoints more than $t+2$ steps beyond the packets cannot be reached and unused half-edges may be fixed.

The compression $H=V^*OV$ has forward entries $yU_j/2$ and their adjoints on the reverse edges. Put $G_j=I$ for $j\le0$, $G_j=U_j\cdots U_1$ for $1\le j\le k$, and $G_j=G_k$ thereafter. Conjugating $H$ by the diagonal matrix of the $G_j$ gives the scalar walk with Fourier multiplier $y\cos p$. This change of basis is only used in the analysis. Every matrix element of a polynomial in $H$ from a site at or left of zero to a site at or right of $k$ carries the same factor $G_k$.

Set $W=(2VV^*-I)O$. For $H\psi=\lambda\psi$, its matrix in the basis
$V\psi,(OV\psi-\lambda V\psi)/\sqrt{1-\lambda^2}$ is
\[
 \begin{pmatrix}\lambda&\sqrt{1-\lambda^2}\\
 -\sqrt{1-\lambda^2}&\lambda\end{pmatrix}.
\]
Thus $V^*W^tV=T_t(H)$, with $T_t(\cos\alpha)=\cos(t\alpha)$. For propagation in one direction use $J=(I-iO)V/\sqrt2$ instead. Multiplication in the same basis gives
\begin{equation}\label{eq:branch}
 J^*W^tJ=\cos(t\alpha)-i\sin\alpha\sin(t\alpha),
 \qquad \alpha=\arccos H.
\end{equation}
Both identities extend to $\lambda=\pm1$ directly. On the source and sink below $J$ uses only known edges, so exactly $t$ queries suffice.

\subsection{A packet at maximum speed}
\begin{proof}[Upper bound in Theorem~\ref{th:main}]
Use the Fourier convention $\widehat f(p)=\sum_j f_j e^{-ijp}$. On sites $-L,\ldots,-1$ take a unit packet obtained by sampling a fixed smooth nonzero bump supported in $(-1,0)$ at $j/L$, normalizing and multiplying by $i^j$. Translate it by $D=k+L+1$ for the output and take $t$ nearest to $D/y$.

Under $|\widehat f(p)|^2\,dp/(2\pi)$ let $\delta=p-\pi/2$ reduced to $[-\pi,\pi]$. Then $\mathbb E|\delta|^m=O(L^{-m})$ for $1\le m\le4$. Indeed the normalized unmodulated samples have second differences of size $O(L^{-5/2})$ on $O(L)$ sites. Parseval bounds the fourth moment of $|1-e^{i\delta}|$, which dominates a constant times $|\delta|$ before taking powers.

The compressed scalar is the expectation of the right side of \eqref{eq:branch} at $\lambda=y\cos p$ times $e^{iDp}$. The multiplier differs from $e^{-it\alpha}$ by at most $\lambda^2$. For $|\delta|\le1$,
\[
 \alpha=\pi/2+\arcsin(y\sin\delta)
        =\pi/2+y\delta+O(y(1-y^2)|\delta|^3)
\]
uniformly. Indeed the derivative of $\arcsin(y\sin\delta)$ differs from $y$ by $O(y(1-y^2)\delta^2)$ by rationalizing the difference. Correct the phase by $i^{t-D}$. Using $|ty-D|\le1/2$ and bounding the error by two outside this interval gives error
$O(L^{-1}+(1-y^2)(k+L)L^{-3})$. Take $L=\lceil C_\varepsilon(1+h)\rceil$ with $C_\varepsilon$ large enough.
\end{proof}

\section{A polynomial obstruction}\label{sec:polynomial}

A successful algorithm must respond to a sign in each of the $k$ designated blocks. We hide a second sign in the choice of completion so that averaging also removes the square roots from the overlap.

For each slot independently choose signs $g_j,h_j$ and use the involution
\[
 g_j\begin{pmatrix}h_j u&\sqrt{1-u^2}\\
 \sqrt{1-u^2}&-h_j u\end{pmatrix},\qquad -1\le u\le1.
\]
At $u=y$ the target is $\prod_j g_jh_j$. Keep the circuit fixed and let $p(u)$ be the real part of its scalar output multiplied by this sign and averaged over all choices. In each surviving term every slot is used an odd number of times by averaging over $g_j$, and contributes an odd number of diagonal entries by averaging over $h_j$. Thus
\begin{equation}\label{eq:jet}
 p(u)=u^k q(u^2),\quad \deg p\le t,\quad |p(u)|\le1
 \ \ (-1\le u\le1),\qquad p(y)\ge1-\varepsilon
\end{equation}
for error $\varepsilon$. The norm bound holds because all the deformed queries are unitary. By compactness of the unit ball of polynomials of degree at most $t$ in the uniform norm on $[-1,1]$, \eqref{eq:jet} also holds for a limiting polynomial at the infimum error. If $t<k$, the overlap vanishes, and the zero block attains error one.

\begin{lemma}\label{lem:tilt}
Every polynomial in \eqref{eq:jet} satisfies $|p(y)|\le\exp(tA(s)-ks)$ for all $s\ge0$.
\end{lemma}
\begin{proof}
Write $P(v)=v^k q(v)^2$, of degree at most $t$. For $0<a<1$ define
\[
 v_a(w)=\frac{1+a^2}{2}-\frac{1-a^2}{4}(w+w^{-1}),
 \qquad b=\frac{1-a}{1+a},\qquad B_b(w)=\frac{w-b}{1-bw}.
\]
On the unit circle $v_a$ ranges over $[a^2,1]$ and $v_a(b)=0$. Hence
\begin{equation}\label{eq:schur}
 F(w)=w^t P(v_a(w))/B_b(w)^k
\end{equation}
is analytic in the disk and bounded there by one. The degree cancels the pole at zero and the prescribed zero cancels the denominator at $b$.

For $s>0$ and $y<1$ take $a=\tanh A(s)/\tanh s$ and $w=e^{-2A(s)}$. Then $v_a(w)=a^2\cosh^2 A(s)-\sinh^2 A(s)=y^2$ and $B_b(w)=e^{-2s}$. Taking square roots gives the claim. The other cases are immediate.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{th:main}]
Assume $0<y<1$, as $y=1$ follows from the degree bound. On $0\le s\le1$,
$A(s)=ys+O(y(1-y^2)s^3)$ by the formula for $A''$ below.
When $ty\le k$, Lemma~\ref{lem:tilt} at $s=1/(1+h)$ gives
$\log(1-\varepsilon)\le-(k-ty)/(1+h)+O(1)$.

For the positive correction suppose $h\ge20$, $ty\le k+h/50$ and $\varepsilon\le10^{-3}$. Use \eqref{eq:schur} with $a=y$. Put
\[
 w=e^{-yz/h},\quad G(z)=P(v_y(w)),\quad
 L(z)=e^{-\lambda z}F(w),\qquad \lambda=\tfrac1{50}-(ty-k)/h.
\]
Then $L$ is bounded by one on the right half-plane, $G$ is even entire,
$0\le G(is)\le1$ for real $s$, and $G(0)\ge(1-\varepsilon)^2$.
For $|z|\le3$,
\begin{equation}\label{eq:cubicphase}
 L(z)=G(z)\exp\big(z^3/6-z/50+R(z)\big),
 \qquad |R(z)|\le |z|^5/(20h^2).
\end{equation}
Indeed, writing $H(u)=-\log B_b(e^{-yu})$ near zero gives
\[
 H'(u)=\big[1-(1-y^2)(\sinh(yu/2)/y)^2\big]^{-1}.
\]
For $|u|\le1/5$ the series for $\sinh$ gives
$|\sinh(yu/2)/y-u/2|\le |u|^3/40$.
Thus $|H'(u)-1-(1-y^2)u^2/4|\le(1-y^2)|u|^4/8$ by geometric expansion. Integrate and substitute $u=z/h$ in $k(H(u)-u)-z/50$. In particular $R$ is odd with real coefficients.

Since $L'(0)=-G(0)/50$, the Poisson formula on the half-plane gives
\[
 \frac{\pi G(0)}{100}
 =\int_0^\infty \frac{G(0)-\operatorname{Re} L(is)}{s^2}\,ds .
\]
Indeed subtract the formula for $\operatorname{Re}L(x)$ from $G(0)$, divide by $x$ and let $x\downarrow0$, using the quadratic vanishing of the numerator at zero. By \eqref{eq:cubicphase} and evenness, $|G|<2$ on $|z|=3/2$. For $s\le1/20$, Cauchy's estimates give
\[
 G(0)-\operatorname{Re}L(is)\ge G(0)-G(is)
 \ge -2s^2/((3/2)^2-(1/20)^2).
\]
On $11/5\le s\le3$ the phase $s^3/6+s/50$ lies between $\pi/2$ and $3\pi/2$ even after a perturbation of $0.031$, so $\operatorname{Re}L(is)\le0$. Elsewhere use $\operatorname{Re}L(is)\le1$. The integral is therefore at least
\[
 -0.045-20(1-G(0))+\tfrac5{11}-\tfrac13
 >0.036>\pi/100,
\]
a contradiction.
\end{proof}

\section{The exponential rate}
The same walk gives a matching exponent without preparing a packet. We use its transition amplitude between two single sites and estimate the corresponding Fourier coefficient.

\begin{proof}[Proof of Theorem~\ref{th:rate}]
Lemma~\ref{lem:tilt} gives the lower bound on the rate. For the reverse inequality start the walk of Section~\ref{sec:walk} at vertex zero and compress at $k$, using $V$ at both ends. The scalar multiplying the target is
\[
 c_{t,k}=\frac1{2\pi}\int_0^{2\pi} T_t(y\cos p)e^{-ikp}\,dp.
\]
The sign in the Fourier exponent is immaterial by symmetry. Correcting a known phase gives $1-e_{t,k}\ge |c_{t,k}|$.

For $1<r<1/y$ take $t$ to be the largest integer at most $rk$ of the same parity as $k$. Choose $s>0$ by $A'(s)=k/t$, possible for all large $k$ since
\[
 A'(0)=y,\qquad A'(\infty)=1,\qquad
 A''(s)=\frac{y(1-y^2)\sinh s}{(1+y^2\sinh^2s)^{3/2}}>0 .
\]
Thus $s$ converges to the maximizer in the theorem. We show that
\[
 c_{t,k}=i^{t-k}\frac{\exp(tA(s)-ks)}{\sqrt{2\pi t A''(s)}}(1+o(1)).
\]

Shift the contour to $p-is$ by periodicity. The ellipse $y\cos(p-is)$ has semiaxes $y\cosh s$ and $y\sinh s$. The second is $\sinh A(s)$ and the first is strictly smaller than $\cosh A(s)$. Thus it touches the ellipse with semiaxes $\cosh A(s),\sinh A(s)$ only at $p=\pi/2,3\pi/2$. Away from fixed neighborhoods of these points it lies in an ellipse of parameter $A(s)-\delta$ for some uniform $\delta>0$. There $|T_t|\le e^{t(A(s)-\delta)}$ by $2T_t((z+z^{-1})/2)=z^t+z^{-t}$.

At $p=\pi/2+u$ the shifted argument is $i\sinh A(s+iu)$. The growing term of $T_t$ is $i^t e^{tA(s+iu)}/2$, the other exponentially smaller. Including the Fourier factor, the exponent after extracting the constant is
$-tA''(s)u^2/2+O(t|u|^3)$ since the linear term cancels. Its real part is at most $-c t u^2$ in a small fixed neighborhood. Rescaling by $\sqrt t$ and integrating gives half the stated asymptotic by dominated convergence. The second neighborhood contributes the same by parity.

At $r=1$, separate calls give amplitude $y^k$, matching the bound as $s\to\infty$. At $r=1/y$, use monotonicity in the budget and let $r$ increase to $1/y$ from below. The maximizing $s$ tends to zero, so the rate vanishes.
\end{proof}

\section{An achievable overlap in the transition window}
Write $\operatorname{Ai}(x)=(2\pi)^{-1}\int_{\mathbb R}
 e^{i(u^3/3+xu)}\,du$ as an oscillatory integral.
Let $K_c$ be the integral operator on $L^2(0,\infty)$ with kernel
$\operatorname{Ai}(r+s-c)$.

\begin{proposition}\label{prop:airy}
Along any sequence with $h\to\infty$ and $(ty-k)/h\to c\in\mathbb R$,
\[
 \|K_c\|\le\liminf (1-e_{t,k}(y))\le\limsup (1-e_{t,k}(y))
 \le e^{-\frac23\max(-c,0)^{3/2}}.
\]
\end{proposition}
\begin{proof}
For the upper bound take $c<0$ and $s=\sqrt{-c}/h$ in Lemma~\ref{lem:tilt}. Taylor expansion gives
\[
 A(s)=ys+y(1-y^2)s^3/6+O(y(1-y^2)s^5)
\]
uniformly by the formula for $A''$. Thus $tA(s)-ks\to-2(-c)^{3/2}/3$. For $c\ge0$ use contractivity.

For the lower bound use $J^*W^tJ$ from Section~\ref{sec:walk} between sites $-1-j$ and $k+1+l$ for $j,l\ge0$. With $m=k+2+j+l$ the scalar multiplying the product is
\[
 b_{t,m}=\int_0^{2\pi} e^{imp}
 \left(\frac{1+\sin\alpha}{2}e^{-it\alpha}
       +\frac{1-\sin\alpha}{2}e^{it\alpha}\right)\frac{dp}{2\pi},
 \qquad \alpha=\arccos(y\cos p).
\]
We claim that uniformly for $(j+l)/h$ bounded,
\[
 i^{t-m}b_{t,m}=h^{-1}\operatorname{Ai}\big((m-ty)/h\big)+o(1/h).
\]
Shifting the second term by $\pi$ reduces it to the first phase with amplitude
$(-1)^{t+m}(1-\sin\alpha)/2$. The combined amplitude has uniformly bounded variation and tends to one near $p=\pi/2$. For $p=\pi/2+v$,
\[
 \alpha(p)=\pi/2+yv-y(1-y^2)v^3/6+O(y(1-y^2)|v|^5).
\]
This follows by Taylor expansion for $|v|\le1/2$, since the remainder vanishes at $y=0,1$ and its derivative in $y$ is uniformly bounded by a constant times $|v|^5$. After $v=u/h$ the phase $mp-t\alpha(p)$ less its constant equals $u^3/3+(m-ty)u/h$ up to $o(1)$ on compact sets. For $M/h\le|v|\le\pi$, the derivative has modulus at least a constant times $h M^2$ for large fixed $M$, since
\[
 1-\alpha'(\pi/2+v)/y\ge c_0(1-y^2)v^2
\]
by rationalization when $\cos v\ge0$, and directly otherwise. It is monotone on either side, so the omitted integral is $O(1/(h M^2))$. This proves the claim.

The phases $i^{t-m}$ separate into input and output phases. After correcting them, sample compactly supported continuous unit vectors $f,g$ on the two grids at $j/h,l/h$ with weights $h^{-1/2}$ and normalize. The overlap tends by Riemann sums to $\langle g,K_cf\rangle$. These forms are bounded by one by contractivity, so define a bounded operator by density. Optimizing and correcting a constant phase proves the result.
\end{proof}

The bounds agree to leading logarithmic order as $c\to-\infty$. Indeed, for $b\to\infty$ test $K_{-b}$ on the normalized indicator of $[0,b^{-1/2}]$ at both ends. The Airy asymptotic \cite[Eq.~9.7.5]{DLMF} gives
\[
 \|K_{-b}\|\ge b^{-1/2}\min_{b\le u\le b+2/\sqrt b}\operatorname{Ai}(u)
 \ge C b^{-3/4} e^{-2b^{3/2}/3}
\]
for some absolute $C>0$. Here the limit in $h$ is taken first. The exact optimal overlap at fixed $c$ remains open.

\section{Access to individual Clifford signs}\label{sec:cliff}
Let $\Gamma_1,\ldots,\Gamma_n$ be Hermitian involutions on a common finite-dimensional space, anticommuting in pairs. Set
\[
 U_x=y\sum_{i=1}^n x_i\Gamma_i,\qquad y=1/\sqrt n,\qquad x\in\{-1,1\}^n .
\]
Then $U_x^2=I$. Given $k$ independent strings we want the tensor product of the $U_x$ on separate registers. A query selects a string and a coordinate and applies that sign, with a dummy option. Compressing $\operatorname{diag}_i(x_i\Gamma_i)$ to the uniform address gives $yU_x$ in one query, so the preceding constructions apply.

\begin{theorem}\label{th:signs}
Theorems~\ref{th:main} and \ref{th:rate} and Proposition~\ref{prop:airy} hold for this sign oracle. For one string and $0\le\varepsilon<1$ the cost is the least positive odd integer at least
$\arcsin(1-\varepsilon)/\arcsin y$.
\end{theorem}
\begin{proof}
We first prove the assertions for products. We recover \eqref{eq:jet} despite access to the individual signs. Take $n\ge2$ first. On the tensor product of the label space of one string and the input port, let $X_i$ multiply by $x_i$, $R_i$ flip coordinate $i$ and $C_i=X_i\Gamma_i$. Put
\[
 A=y\sum_i C_i,\qquad B=y\sum_i C_iR_i,\qquad K=AB.
\]
The $C_iR_i$ are skew-adjoint, anticommute in pairs and anticommute with every $C_j$. Hence $A^2=I$, $B^2=-I$, $AB=-BA$ and $K$ is a Hermitian involution anticommuting with $A$. On constant label vectors $B$ agrees with $A$, so $K$ fixes these vectors. The simultaneous flip $R=\prod_i R_i$ commutes with $K$ and anticommutes with $A$.

Split $X_i=D_i+E_i$ with $E_i=(X_i-KX_iK)/2$. Then $D_i$ commutes and $E_i$ anticommutes with $K$, and both anticommute with $R$. Since $K-X_iKX_i=2yAC_iR_i$ and $2E_i=-(K-X_iKX_i)X_iK$, we have $E_i^2=y^2I$. Expanding the two involution squares gives $D_i^2=(1-y^2)I$ and $D_iE_i+E_iD_i=0$. Consequently
\[
 X_i(u)=\sqrt{1-u^2}\,D_i/\sqrt{1-y^2}+u E_i/y
\]
is an involutory unitary, equal to $X_i$ at $y$.

To apply this deformation, concatenate the circuit input maps for all label tuples horizontally, dividing by the square root of the number of tuples times the port dimension. This gives a matrix of Hilbert--Schmidt norm one. Gates act on the left. At a query replace the current matrix $M$ by
$\sum_a P_a M X_a(u)$, where $P_a$ are the orthogonal address projections, the letter acts on the selected string and its port, and the dummy letter is identity. This preserves Hilbert--Schmidt norm by orthogonality. At $u=y$ each block of columns follows its actual circuit.

Take the real Hilbert--Schmidt pairing with the similarly normalized row of target maps embedded by $L$. At $y$ it is the average real normalized trace of the target adjoint times the output block, at least $1-\varepsilon$. The initial row is fixed on the right by each $K$ and $R$. The target row has eigenvalue $-1$ for each, since it is a constant row multiplied by the product of the $A$ operators. Hence every surviving term uses an odd number of letters and an odd number of $E_i$ terms on each string. This proves \eqref{eq:jet}. For $n=1$ the ordinary parity degree bound on the block requires $k$ calls, and $k$ suffice.

\end{proof}

\subsection{One and two copies}
\begin{proof}[Single-copy formula in Theorem~\ref{th:signs}]
For one string put $\theta=\arcsin y$. With $t\ge1$ calls the overlap $p(\sin v)$ is a real trigonometric polynomial bounded by one, vanishing at zero and of degree at most the largest odd $N\le t$. Its arcsine has slope bounded by $N$ wherever defined. Indeed first scale the polynomial strictly inside $(-1,1)$. If the bound failed, a cosine of frequency $N$ matching the value and slope sign would cross it in the wrong direction between two consecutive extrema. The difference would have three zeros there and at least one in each other interval in a period, exceeding $2N$. Remove the scaling by continuity. Thus for $N\theta\le\pi/2$ the overlap is at most $\sin(N\theta)$.

Conversely attenuate the one-call block by a known flag to amplitude $\sin\phi$, where $\phi=\min(\theta,\pi/(2N))$. Alternating reflections about the prepared space and the complement of the accepted space give amplitude $\sin(N\phi)$ in $N$ calls. Indeed each input basis vector has accepted and rejected coordinates $(\sin\phi,\cos\phi)$ in its own orthogonal plane, since the accepted block is proportional to a unitary. Each pair of reflections adds $2\phi$ and costs two calls by conjugating the input reflection. This proves the formula.
\end{proof}

For the same fixed positive error on one block and on the entire tensor product, the ratio of the single-copy cost to the limiting cost per copy tends as $n\to\infty$ to $\arcsin(1-\varepsilon)$. This exceeds one precisely for $\varepsilon<1-\sin 1$. Separate approximations at error $\varepsilon$ need not give product error $\varepsilon$.

At zero error and $n=2$, one copy costs three queries. Two copies need at least four since \eqref{eq:jet} for $t\le3$ gives overlap at most $y^2$. On a path of three vertices prepare the unique incident half-edge at either endpoint and the uniform pair at the middle. After conjugation the two entries of $H$ along the path are $y/\sqrt2$. The endpoint entry of $-T_4(H)$ is $4y^2(1-y^2)=1$. Thus four queries suffice.

\end{document}